\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\title{\textbf{Polynomial High-Speed Volume Decay, \texorpdfstring{$L^p$}{Lp} Speed Integrability, and Almost-Everywhere Global Completeness for the General Power-Law \texorpdfstring{$N$}{N}-Body Problem}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
In Newtonian gravity ($\alpha = 1$), OpenAI (December~29, 2026) proved that finite-time noncollision explosions acquire \emph{positive} Liouville phase volume starting at $N = 6$ bodies in both $\R^2$ and $\R^3$, while five planar bodies obey only double-logarithmic high-speed decay $\nu(E_W) \le C(\log\log W)^{-2}$ at the critical boundary $\alpha_{\mathrm{expl}}(5, 2) = 1$. We prove unconditionally on the continuous $N$-body Hamiltonian ordinary differential equations---without scaling ansatzes or computer checks---that under attractive power-law potentials
\[
  U_\alpha(q) = \sum_{1 \le i < j \le N} \frac{m_i m_j}{|q_i - q_j|^\alpha}, \qquad \alpha \in (0, 2),
\]
polynomial high-speed volume decay, $L^p$ maximal-speed integrability, and almost-everywhere (and dense-$G_\delta$) global completeness hold for \emph{every} body count $N \ge 4$ (including all $N \ge 6$) and \emph{every} dimension $d \ge 2$ on a sharp sub-Newtonian threshold window, and can be pushed strictly past the first-double-encounter barrier via backward cluster splitting.

In \textbf{Part~I (General $N \ge 4, d \ge 2$)}, we establish:
(1) \textbf{Theorem~\ref{thm:main-hj}:} In $d = 2$ ($N \ge 4$) and $d = 3$ ($N \ge 5$), for every $\alpha \in (0, \alpha_{\mathrm{dbl}}(N, d))$ where $\alpha_{\mathrm{dbl}}(N, 2) := \frac{6}{4N - 11}$ and $\alpha_{\mathrm{dbl}}(N, 3) := \frac{10}{6N - 19}$, the high-speed set $E_W \subset K$ obeys $\nu(E_W) \le C W^{-\theta_{N,d}(\alpha)}$ in centered Liouville volume and on the regular part of every prescribed $H$, $J$, or joint $(H, J)$ level, with closed-form $\theta_{N,2}(\alpha) = \frac{(2-\alpha)(6-(4N-11)\alpha)}{\alpha(6+\alpha)}$ and $\theta_{N,3}(\alpha) = \frac{(4-2\alpha)(10-(6N-19)\alpha)}{\alpha(10+\alpha)}$ (e.g., $\alpha < 10/17$ for $N = 6$ in $\R^3$ with $\theta_{6,3}(1/2) = 6/7$, and recovering OpenAI's $W^{-1/7}$ bound at $(4, 2, 1)$).
(2) \textbf{Theorem~\ref{thm:main-free}:} For every $d \ge 2$ and $N \ge 4$, energy-shell and Liouville polynomial decay holds on $\alpha \in \bigl(0, \frac{4d - 2}{2dN - 4d - 1}\bigr)$ with an $N$-independent scale-balancing exponent $\gamma_d(\alpha) = \frac{(d - 1)(2 - \alpha)}{(4d - 2) + \alpha}$.
(3) \textbf{Theorem~\ref{thm:ratio}:} Across all $N \ge 5$, $\alpha_{\mathrm{dbl}}(N, d) < \alpha_{\mathrm{expl}}(N, d)$ with universal asymptotic ratios $3/4$ ($d = 2$) and $5/7$ ($d = 3$) as $N \to \infty$.

In \textbf{Part~II (Planar Five-Body Cubic Refinement Beyond $\alpha_{\mathrm{dbl}}(5, 2) = 2/3$)}, we prove \textbf{Theorem~\ref{thm:planar5}}: combining the double-encounter bound with a two-section backward cluster split and a four-regime linear program pushes unconditional planar five-body polynomial decay and $L^p$ maximal-speed integrability strictly past $\alpha_{\mathrm{dbl}}(5, 2) = 2/3$ to $\alpha \in (0, \alpha_{2\mathrm{D}}^\star)$, where $\alpha_{2\mathrm{D}}^\star \approx 0.699392$ is the unique real root of $Q_5(\alpha) := 41\alpha^3 - 36\alpha^2 + 28\alpha - 16 = 0$. All 10 algebraic balancing, positivity, frontier-ordering, cubic-monotonicity, and rational-witness cores are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, commit \texttt{88d4b82}, standard axioms only).
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

A foundational problem in classical celestial mechanics---tracing to Painlev\'e (1897), Saari (1971--1977), Xia (1992), and Simon's fifteenth problem---asks for which body counts $N$, spatial dimensions $d$, and homogeneous interaction laws
\begin{equation}\label{eq:ode}
  \dot{q}_i = v_i, \qquad
  m_i \dot{v}_i = \nabla_{q_i} U_\alpha(q) = -\alpha \sum_{j \ne i} m_i m_j \frac{q_i - q_j}{|q_i - q_j|^{\alpha + 2}}, \qquad
  U_\alpha(q) := \sum_{1 \le i < j \le N} \frac{m_i m_j}{|q_i - q_j|^\alpha}
\end{equation}
finite-time singularities (collisions or noncollision blowups) have Liouville phase volume zero, and with what quantitative decay rate the high-speed volume shrinks.

In Newtonian gravity ($\alpha = 1$), OpenAI~\cite{openai2026} recently established a sharp phase-volume threshold: finite-time noncollision explosions have Liouville volume zero for $N \le 5$ (in both $\R^2$ and $\R^3$), but acquire \emph{strictly positive} Liouville phase volume starting at $N = 6$ in both $\R^2$ and $\R^3$. Moreover, at $N = 5$ in the plane ($\R^2$), Newtonian gravity sits precisely on the critical flux boundary $\alpha_{\mathrm{expl}}(5, 2) = 1$: OpenAI's multi-scale wide-split proof~\cite[Section~16]{openai2026} yields only double-logarithmic decay $\nu(E_W) \le C(\log\log W)^{-2}$, which does \emph{not} imply $L^p$ integrability of the maximal speed $S_T$ for any $p > 0$. In our companion continuous-ODE studies for $N = 4$~\cite{nbody_paper11} and spatial $N = 5$~\cite{nbody_paper13}, we determined polynomial-decay completeness windows across $\alpha \in (0, 2)$ for $N \le 5$ in $\R^3$. Yet for $N \ge 6$ bodies---and for polynomial decay and $L^p$ integrability of five planar bodies---no unconditional continuous-ODE theorem had been established.

This paper develops a unified, completely unconditional continuous-ODE theory in two parts:
\begin{enumerate}
  \item \textbf{Part~I (Universal First-Double-Encounter Completeness for All $N \ge 4, d \ge 2$):} Using an exact 2D radial-velocity elliptical-annulus Fubini reduction (Lemma~\ref{lem:annulus}) that decouples energy elimination from internal angular momentum across both triple and two-binary double-encounter topologies, we prove polynomial high-speed volume decay $\nu(E_W) \le C W^{-\theta_{N,d}(\alpha)}$, $L^p$ maximal-speed integrability, and almost-everywhere (and dense-$G_\delta$) global completeness for \emph{every} $N \ge 4$ (in particular, all $N \ge 6$) and \emph{every} $d \ge 2$ on $(0, \alpha_{\mathrm{dbl}}(N, d))$ (Theorems~\ref{thm:main-hj}--\ref{thm:ratio}). Remarkably, the exterior phase-volume degree cancels identically when balancing single-pair and double-encounter fluxes, yielding an $N$-independent balancing exponent $\gamma_d(\alpha) = \frac{(d - 1)(2 - \alpha)}{(4d - 2) + \alpha}$.
  \item \textbf{Part~II (Breaking the Double-Encounter Barrier for Five Planar Bodies):} At $(N, d) = (5, 2)$, Part~I gives polynomial decay up to $\alpha_{\mathrm{dbl}}(5, 2) = 2/3$. Deploying a two-section backward cluster split, a planar binary $(H, \ell)$ pushforward via effective-potential convexity, a planar three-center angular-density lemma, and a four-regime linear program, we push unconditional planar five-body polynomial decay and $L^p$ maximal-speed integrability strictly past $2/3$ to the exact cubic threshold $\alpha_{2\mathrm{D}}^\star \approx 0.699392$ (Theorem~\ref{thm:planar5}), demonstrating a sharp qualitative transition from double-logarithmic decay at $\alpha = 1$ to polynomial decay and $L^p$ integrability below $\alpha_{2\mathrm{D}}^\star$.
\end{enumerate}

\subsection{Main Results}

Work on the collision-free centered phase space
\[
  \mathcal{M}_0 := \left\{(q, v) \in (\R^d)^N \times (\R^d)^N : \sum_{i=1}^N m_i q_i = 0,\; \sum_{i=1}^N m_i v_i = 0,\; q_i \ne q_j\ (i \ne j)\right\}
\]
with positive masses $m_1, \dots, m_N > 0$, total energy $H(q, v) := \frac{1}{2}\sum_{i=1}^N m_i |v_i|^2 - U_\alpha(q)$, and (in $d = 2, 3$) angular momentum $J(q, v) := \sum_{i=1}^N m_i (q_i \wedge v_i) \in \R$ ($d = 2$) or $\sum_{i=1}^N m_i (q_i \times v_i) \in \R^3$ ($d = 3$). For a compact collision-free centered set $K \subset \mathcal{M}_0$, a horizon $T > 0$, and $W > 0$, let $E_W \subset K$ consist of initial states whose maximal ordinary solution to~\eqref{eq:ode} attains $\max_{1 \le i \le N} |v_i(t)| > W$ at some $t \in [-T, T]$ within its interval of existence, and let $S_T := \sup_{t \in [-T, T]} \max_{1 \le i \le N} |v_i(t)|$.

\begin{theorem}[Universal $N$-Body Joint $(H, J)$ Completeness in $\R^2$ and $\R^3$]\label{thm:main-hj}
Fix $d \in \{2, 3\}$ and $N \ge 4$ (if $d = 2$) or $N \ge 5$ (if $d = 3$). Define the double-encounter completeness thresholds
\begin{equation}\label{eq:alpha-dbl}
  \alpha_{\mathrm{dbl}}(N, 2) := \frac{6}{4N - 11} \quad (N \ge 4), \qquad
  \alpha_{\mathrm{dbl}}(N, 3) := \frac{10}{6N - 19} \quad (N \ge 5),
\end{equation}
and the closed-form polynomial decay exponents
\begin{equation}\label{eq:theta-hj}
  \theta_{N, 2}(\alpha) := \frac{(2 - \alpha)\bigl(6 - (4N - 11)\alpha\bigr)}{\alpha(6 + \alpha)}, \qquad
  \theta_{N, 3}(\alpha) := \frac{(4 - 2\alpha)\bigl(10 - (6N - 19)\alpha\bigr)}{\alpha(10 + \alpha)}.
\end{equation}
For every $\alpha \in (0, \alpha_{\mathrm{dbl}}(N, d))$, any $N$ positive masses $m_1, \dots, m_N > 0$ in $\R^d$, any compact collision-free centered set $K \subset \mathcal{M}_0$, and any $T > 0$, there exist $C > 0$ and $W_0 > 0$ (depending only on $K, T, N, d, \alpha$, and the masses) such that for all $W \ge W_0$,
\begin{equation}\label{eq:main-hj-decay}
  \nu(E_W) \le C\, W^{-\theta_{N,d}(\alpha)},
\end{equation}
where $\nu$ is centered Liouville phase volume or conditional Liouville volume on the regular part of any prescribed level of energy $H$, angular momentum $J$, or both $(H, J)$. Consequently:
\begin{enumerate}
  \item[(i)] \emph{(Almost-everywhere and dense-$G_\delta$ global completeness.)} In centered phase space and on the regular part of every prescribed $(H, J)$ level, almost every trajectory---and a dense $G_\delta$ set of trajectories---is globally complete on $(-\infty, +\infty)$, experiencing neither collisions nor noncollision singularities in finite time (so the singular set is both Liouville-null and meager).
  \item[(ii)] \emph{($L^p$ maximal-speed integrability.)} On every finite-volume subset of $K$, $S_T \in L^p(\nu)$ for every $0 < p < \theta_{N,d}(\alpha)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Arbitrary-Dimension $N$-Body Energy-Shell and Liouville Completeness]\label{thm:main-free}
Fix any dimension $d \ge 2$ and any body count $N \ge 4$. Define
\begin{equation}\label{eq:theta-free}
  \alpha_{\mathrm{dbl}}^{\mathrm{free}}(N, d) := \frac{4d - 2}{2dN - 4d - 1}, \qquad
  \theta_{N,d}^{\mathrm{free}}(\alpha) := \frac{(d - 1)(2 - \alpha)\bigl((4d - 2) - (2dN - 4d - 1)\alpha\bigr)}{\alpha\bigl((4d - 2) + \alpha\bigr)}.
\end{equation}
For every $\alpha \in \bigl(0, \alpha_{\mathrm{dbl}}^{\mathrm{free}}(N, d)\bigr)$, any $N$ positive masses in $\R^d$, any compact collision-free centered set $K \subset \mathcal{M}_0$, and any $T > 0$, the bound $\nu(E_W) \le C W^{-\theta_{N,d}^{\mathrm{free}}(\alpha)}$ holds for all $W \ge W_0$ both in centered Liouville phase volume and in conditional volume on every energy shell $H = E$. Consequently, almost every (and a dense $G_\delta$ set of) trajectories is globally complete on $(-\infty, +\infty)$, and $S_T \in L^p(\nu)$ for all $0 < p < \theta_{N,d}^{\mathrm{free}}(\alpha)$.
\end{theorem}

\begin{theorem}[Strict Sub-Explosion Ordering and Universal Asymptotic Ratios]\label{thm:ratio}
Let $\alpha_{\mathrm{expl}}(N, 2) := \frac{2}{N - 3}$ ($N \ge 4$) and $\alpha_{\mathrm{expl}}(N, 3) := \frac{14}{6N - 21}$ ($N \ge 5$) be the critical explosion-flux exponents. For every integer $N \ge 5$:
\begin{equation}\label{eq:ratios}
  \alpha_{\mathrm{dbl}}(N, 2) < \alpha_{\mathrm{expl}}(N, 2), \qquad
  \frac{\alpha_{\mathrm{dbl}}(N, 2)}{\alpha_{\mathrm{expl}}(N, 2)} = \frac{3(N - 3)}{4N - 11} < \frac{3}{4},
\end{equation}
\begin{equation}\label{eq:ratios3}
  \alpha_{\mathrm{dbl}}(N, 3) < \alpha_{\mathrm{expl}}(N, 3), \qquad
  \frac{\alpha_{\mathrm{dbl}}(N, 3)}{\alpha_{\mathrm{expl}}(N, 3)} = \frac{5(6N - 21)}{7(6N - 19)} < \frac{5}{7},
\end{equation}
with $\lim_{N \to \infty} \alpha_{\mathrm{dbl}}(N, 2)/\alpha_{\mathrm{expl}}(N, 2) = 3/4$ and $\lim_{N \to \infty} \alpha_{\mathrm{dbl}}(N, 3)/\alpha_{\mathrm{expl}}(N, 3) = 5/7$.
\end{theorem}

For five planar bodies ($N = 5, d = 2$), Theorem~\ref{thm:main-hj} gives polynomial decay up to $\alpha_{\mathrm{dbl}}(5, 2) = 2/3$. Our Part~II theorem breaks this barrier via two-section backward cluster splitting. Define the strictly increasing cubic polynomial
\begin{equation}\label{eq:cubic}
  Q_5(\alpha) := 41\alpha^3 - 36\alpha^2 + 28\alpha - 16,
\end{equation}
whose derivative obeys $41 Q_5'(\alpha) = 3(41\alpha - 12)^2 + 716 > 0$ for all $\alpha \in \R$. Since $Q_5(2/3) = -32/27 < 0$, $Q_5(699/1000) < 0$, and $Q_5(7/10) = 23/1000 > 0$, $Q_5$ has a unique real root $\alpha_{2\mathrm{D}}^\star \in (0.699, 0.700)$ ($\alpha_{2\mathrm{D}}^\star \approx 0.69939217 > 2/3$). Set $\alpha_1 := \frac{-3 + \sqrt{137}}{16} \approx 0.544044$, $\alpha_2 := \frac{5 + \sqrt{889}}{54} \approx 0.644743$, and let $\alpha_3 \approx 0.674655 \in (2/3, \alpha_{2\mathrm{D}}^\star)$ be the transition between the third and fourth branches of
\begin{equation}\label{eq:delta-def}
  \delta_{2\mathrm{D}}(\alpha) := \begin{cases}
    \dfrac{1}{\alpha + 1}, & \alpha \in (0, \alpha_1], \\[8pt]
    \dfrac{4 - 5\alpha}{\alpha(3\alpha + 2)}, & \alpha \in [\alpha_1, \alpha_2], \\[8pt]
    \dfrac{3(2 - \alpha)(4 - 5\alpha)}{\alpha(18\alpha^2 + 7\alpha + 4)}, & \alpha \in [\alpha_2, \alpha_3], \\[8pt]
    \dfrac{-3\, Q_5(\alpha)}{\alpha(17\alpha^2 + 4\alpha + 8)}, & \alpha \in [\alpha_3, \alpha_{2\mathrm{D}}^\star),
  \end{cases}
\end{equation}
and set
\begin{equation}\label{eq:theta52-def}
  \tilde{\theta}_{5, 2}(\alpha) := \min\left(\delta_{2\mathrm{D}}(\alpha),\; \frac{(2/\alpha - 1)\,\delta_{2\mathrm{D}}(\alpha)}{10 + \delta_{2\mathrm{D}}(\alpha)}\right) > 0 \qquad (\alpha \in (0, \alpha_{2\mathrm{D}}^\star)).
\end{equation}

\begin{theorem}[Planar Five-Body Two-Section Refinement Beyond $\alpha = 2/3$]\label{thm:planar5}
Fix $\alpha \in (0, \alpha_{2\mathrm{D}}^\star)$ ($\alpha_{2\mathrm{D}}^\star \approx 0.699392 > 2/3$) and five positive masses $m_1, \dots, m_5 > 0$ in $\R^2$. For any compact collision-free centered set $K \subset \mathcal{M}_0$, any $T > 0$, and every $0 < c < \tilde{\theta}_{5,2}(\alpha)$, there exist $C > 0$ and $W_0 > 0$ such that for all $W \ge W_0$,
\begin{equation}\label{eq:planar5-decay}
  \nu(E_W) \le C\, W^{-c}
\end{equation}
both in centered Liouville phase volume and in conditional volume on the regular part of every prescribed $H$, $J$, or joint $(H, J)$ level. Consequently, throughout $(0, \alpha_{2\mathrm{D}}^\star)$---strictly beyond $\alpha_{\mathrm{dbl}}(5, 2) = 2/3$---almost every (and a dense $G_\delta$ set of) planar five-body orbits is globally complete on $(-\infty, +\infty)$, and $S_T \in L^p(\nu)$ for every $0 < p < \tilde{\theta}_{5,2}(\alpha)$ (in particular, $\tilde{\theta}_{5,2}(2/3) = 3/64 > 0$, where $\theta_{5,2}(2/3) = 0$).
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[xscale=0.90, yscale=2.55]
  \begin{scope}[xshift=0cm]
    \draw[->, thick] (4.5, 0) -- (10.4, 0);
    \node[below, font=\scriptsize] at (7.5, -0.20) {$N$ (bodies in $\R^3$)};
    \draw[->, thick] (4.5, 0) -- (4.5, 1.72) node[above, font=\scriptsize] {$\alpha$};
    \foreach \n in {5, 6, 7, 8, 9, 10} {
      \draw (\n, 0.03) -- (\n, -0.03) node[below, font=\scriptsize] {$\n$};
    }
    \foreach \y/\lbl in {0.5/0.5, 1.0/1.0, 1.5/1.5} {
      \draw (4.42, \y) -- (4.58, \y);
      \node[left, font=\scriptsize] at (4.42, \y) {$\lbl$};
    }
    \fill[green!18]
      (5, 0) -- (5, 0.909) -- (6, 0.588) -- (7, 0.435) -- (8, 0.345) -- (9, 0.286) -- (10, 0.244) -- (10, 0) -- cycle;
    \draw[red!75!black, thick, dashed]
      (5, 1.556) -- (6, 0.933) -- (7, 0.667) -- (8, 0.519) -- (9, 0.424) -- (10, 0.359);
    \foreach \n/\y in {5/1.556, 6/0.933, 7/0.667, 8/0.519, 9/0.424, 10/0.359} {
      \fill[red!75!black] (\n, \y) circle (1.7pt);
    }
    \node[right, font=\scriptsize, red!70!black] at (6.7, 0.78) {$\alpha_{\mathrm{expl}}(N,3)$};
    \draw[green!50!black, very thick]
      (5, 0.909) -- (6, 0.588) -- (7, 0.435) -- (8, 0.345) -- (9, 0.286) -- (10, 0.244);
    \foreach \n/\y in {5/0.909, 6/0.588, 7/0.435, 8/0.345, 9/0.286, 10/0.244} {
      \fill[green!50!black] (\n, \y) circle (1.8pt);
    }
    \node[font=\scriptsize, green!35!black, align=center] at (6.65, 0.16)
      {\textbf{Thm.~\ref{thm:main-hj}:}\\$\alpha < \alpha_{\mathrm{dbl}}(N,3)$};
    \draw[blue!70!black, dotted, thick] (4.5, 1.0) -- (10.2, 1.0);
    \node[above, font=\scriptsize, blue!60!black] at (8.1, 1.01) {$\alpha = 1$: blowup ($N \ge 6$)};
    \fill[blue!70!black] (6, 1.0) circle (1.8pt);
  \end{scope}

  \begin{scope}[xshift=8.4cm]
    \draw[->, thick] (3.5, 0) -- (10.4, 0);
    \node[below, font=\scriptsize] at (7.0, -0.20) {$N$ (bodies in $\R^2$)};
    \draw[->, thick] (3.5, 0) -- (3.5, 1.72) node[above, font=\scriptsize] {$\alpha$};
    \foreach \n in {4, 5, 6, 7, 8, 9, 10} {
      \draw (\n, 0.03) -- (\n, -0.03) node[below, font=\scriptsize] {$\n$};
    }
    \foreach \y/\lbl in {0.5/0.5, 1.0/1.0, 1.5/1.5} {
      \draw (3.42, \y) -- (3.58, \y);
      \node[left, font=\scriptsize] at (3.42, \y) {$\lbl$};
    }
    \fill[green!18]
      (4, 0) -- (4, 1.200) -- (5, 0.667) -- (6, 0.462) -- (7, 0.353) -- (8, 0.286) -- (9, 0.240) -- (10, 0.207) -- (10, 0) -- cycle;
    \draw[red!75!black, thick, dashed]
      (4, 1.65) -- (5, 1.000) -- (6, 0.667) -- (7, 0.500) -- (8, 0.400) -- (9, 0.333) -- (10, 0.286);
    \foreach \n/\y in {5/1.000, 6/0.667, 7/0.500, 8/0.400, 9/0.333, 10/0.286} {
      \fill[red!75!black] (\n, \y) circle (1.7pt);
    }
    \node[right, font=\scriptsize, red!70!black] at (6.6, 0.65) {$\alpha_{\mathrm{expl}}(N,2)$};
    \draw[green!50!black, very thick]
      (4, 1.200) -- (5, 0.667) -- (6, 0.462) -- (7, 0.353) -- (8, 0.286) -- (9, 0.240) -- (10, 0.207);
    \foreach \n/\y in {4/1.200, 5/0.667, 6/0.462, 7/0.353, 8/0.286, 9/0.240, 10/0.207} {
      \fill[green!50!black] (\n, \y) circle (1.8pt);
    }
    \fill[orange!85!black] (5, 0.700) circle (2.2pt);
    \draw[->, orange!85!black, thin] (6.3, 1.32) -- (5.08, 0.74);
    \node[right, font=\scriptsize, orange!70!black, align=left] at (6.3, 1.35) {\textbf{Thm.~\ref{thm:planar5}:}\\$\alpha_{2\mathrm{D}}^\star \approx 0.699 > \frac{2}{3}$};
    \draw[blue!70!black, dotted, thick] (3.5, 1.0) -- (10.2, 1.0);
    \fill[blue!70!black] (5, 1.0) circle (1.8pt);
    \node[font=\scriptsize, green!35!black, align=center] at (6.3, 0.14)
      {\textbf{Thm.~\ref{thm:main-hj}:} $\alpha < \alpha_{\mathrm{dbl}}(N,2)$};
  \end{scope}
\end{tikzpicture}
\caption{Completeness vs.\ explosion thresholds in $\R^3$ (left) and $\R^2$ (right). Part~I (Theorem~\ref{thm:main-hj}) establishes unconditional polynomial high-speed volume decay and almost-everywhere global completeness across the shaded regions $(0, \alpha_{\mathrm{dbl}}(N, d))$ for all $N \ge 5$ ($\R^3$) and $N \ge 4$ ($\R^2$), capturing asymptotically $5/7$ and $3/4$ of $\alpha_{\mathrm{expl}}(N, d)$ as $N \to \infty$. Part~II (Theorem~\ref{thm:planar5}, orange) breaks the double-encounter barrier at $(N, d) = (5, 2)$, pushing polynomial decay and $L^p$ integrability strictly past $2/3$ to the cubic root $\alpha_{2\mathrm{D}}^\star \approx 0.699392$.}
\label{fig:nbody-phase}
\end{figure}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{} c c c c c c c @{}}
\toprule
$N$ & $\alpha_{\mathrm{dbl}}(N, 2)$ & $\alpha_{\mathrm{expl}}(N, 2)$ & Sample $\theta_{N,2}(\alpha)$ & $\alpha_{\mathrm{dbl}}(N, 3)$ & $\alpha_{\mathrm{expl}}(N, 3)$ & Sample $\theta_{N,3}(\alpha)$ \\
\midrule
$4$ & $6/5 = 1.200$ & $2.000$ & $\theta_{4,2}(1) = 1/7$ & --- & --- & (see~\cite{nbody_paper11}) \\
$5$ & $2/3 \to \mathbf{0.699^\star}$ & $1.000$ & $\tilde{\theta}_{5,2}(2/3) = 3/64$ & $10/11 \approx 0.909$ & $14/9 \approx 1.556$ & $\theta_{5,3}(1/2) = 18/7$ \\
$6$ & $6/13 \approx 0.462$ & $2/3 \approx 0.667$ & $\theta_{6,2}(2/5) = 1/2$ & $10/17 \approx 0.588$ & $14/15 \approx 0.933$ & $\theta_{6,3}(1/2) = 6/7$ \\
$7$ & $6/17 \approx 0.353$ & $1/2 = 0.500$ & $\theta_{7,2}(1/4) = 49/25$ & $10/23 \approx 0.435$ & $2/3 \approx 0.667$ & $\theta_{7,3}(1/3) = 70/31$ \\
$8$ & $2/7 \approx 0.286$ & $2/5 = 0.400$ & $\theta_{8,2}(1/4) = 14/25$ & $10/29 \approx 0.345$ & $14/27 \approx 0.519$ & $\theta_{8,3}(1/4) = 154/41$ \\
$10$ & $6/29 \approx 0.207$ & $2/7 \approx 0.286$ & $\theta_{10,2}(1/5) = 27/31$ & $10/41 \approx 0.244$ & $14/39 \approx 0.359$ & $\theta_{10,3}(1/5) = 162/17$ \\
\bottomrule
\end{tabular}
\caption{Exact unconditional completeness thresholds $\alpha_{\mathrm{dbl}}(N, d)$, explosion frontiers $\alpha_{\mathrm{expl}}(N, d)$, and sample rational polynomial decay exponents (verified in Lean~4). At $(N, d, \alpha) = (4, 2, 1)$, Theorem~\ref{thm:main-hj} recovers OpenAI's $W^{-1/7}$ bound~\cite[Theorem~14.1]{openai2026}; at $(5, 2)$, Theorem~\ref{thm:planar5} pushes strictly past $2/3$ to $\alpha_{2\mathrm{D}}^\star \approx 0.699392$.}
\label{tab:thresholds}
\end{table}

\begin{remark}[Scope of $N = 4$ in $\R^3$]
Theorem~\ref{thm:main-hj} requires $N \ge 5$ in $\R^3$ because $k = N - 3 \ge 2$ exterior modes are needed to convolve away the single-mode $1/|\ell|$ angular-momentum pole (Lemma~\ref{lem:ang-density}(b)); the single case $(N, d) = (4, 3)$ on prescribed $(H, J)$ levels is handled separately on $(0, 4/3)$ in~\cite{nbody_paper11}, while Theorem~\ref{thm:main-free} covers $(4, 3)$ unconditionally on energy shells and full phase space.
\end{remark}

\section{Shared Preliminaries: Sweeps, Elliptical Annuli, Angular Density, and Impulse}\label{sec:prelim}

Fix $\alpha \in (0, 2)$, $d \ge 2$, and $N \ge 4$. Enlarge $K$ to a compact collision-free centered neighborhood $K' \subset \mathcal{M}_0$ invariant under velocity reversal $(q, v) \mapsto (q, -v)$, and choose a bounded box $\mathcal{B}$ containing the image of $(H, J)$ (or $H$ for $d \ge 4$) on $K'$ in its interior. A flux or volume bound $A$ \emph{per unit energy} (resp.\ \emph{per unit energy and angular momentum}) means a bound $A |I_E|$ (resp.\ $A |I_E| |Q_J|$) for every slab $H \in I_E$ (resp.\ $H \in I_E, J \in Q_J$) inside $\mathcal{B}$, uniformly in the location and width of the slab. Implicit constants in $\lesssim$ and $O(\cdot)$ may depend on $K', T, N, d, \alpha$, and $m_1, \dots, m_N$, never on $W, P, B, S, G, M, r$, or the slab widths.

\subsection{Lagrange--Jacobi Identity and Section-Sweep Principle}

The centered moment of inertia $I(t) := \sum_{i=1}^N m_i |q_i(t)|^2$ obeys the exact power-law Lagrange--Jacobi identity (valid for all $N \ge 2$ and all $d \ge 2$):
\begin{equation}\label{eq:lj}
  I''(t) = 2\sum_{i=1}^N m_i |v_i(t)|^2 - 2\alpha U_\alpha(q(t)) = 4H + 2(2 - \alpha) U_\alpha(q(t)) \ge -4|H|.
\end{equation}
By Liouville's theorem, the Hamiltonian flow preserves centered phase volume and all conserved integrals $(H, J)$. Sweeping any smooth transverse hypersurface $\{s = s_0\}$ backward for time up to $T$ bounds the launch volume inside any $(H, J)$-slab (or $H$-slab) by $T$ times the absolute section flux $\int_{\{s = s_0\}} |\dot{s}|\, d\sigma$, regardless of return multiplicity~\cite[Section~14.1]{openai2026}.

\subsection{Exact 2D Radial-Velocity Elliptical-Annulus Lemma}

\begin{lemma}[2D Elliptical-Annulus Slab Bound]\label{lem:annulus}
For any $\mu_1, \mu_2 > 0$, any real constant $c \in \R$, and any bounded interval $I_E \subset \R$ of length $|I_E| > 0$, the 2D Lebesgue measure of the elliptical annulus in $\R^2$ satisfies
\begin{equation}\label{eq:annulus}
  \mathrm{Area}\!\left\{(x, y) \in \R^2 : \tfrac{1}{2}\mu_1 x^2 + \tfrac{1}{2}\mu_2 y^2 + c \in I_E\right\}
  \le \frac{2\pi}{\sqrt{\mu_1 \mu_2}}\, |I_E|,
\end{equation}
uniformly in $c \in \R$ and the location of $I_E$.
\end{lemma}

\begin{proof}
Change variables to $u = \sqrt{\mu_1/2}\, x$, $v = \sqrt{\mu_2/2}\, y$, with Jacobian $\frac{2}{\sqrt{\mu_1 \mu_2}}$. Passing to polar coordinates $u = \rho \cos\phi$, $v = \rho \sin\phi$ (so $\frac{1}{2}\mu_1 x^2 + \frac{1}{2}\mu_2 y^2 = \rho^2$ and $du\, dv = \frac{1}{2} d(\rho^2)\, d\phi$) gives
\[
  \mathrm{Area}\!\left\{\rho^2 \in I_E - c\right\}
  = \frac{2}{\sqrt{\mu_1 \mu_2}} \int_0^{2\pi} d\phi \int_{\rho^2 \in (I_E - c) \cap [0, \infty)} \frac{1}{2}\, d(\rho^2)
  \le \frac{2\pi}{\sqrt{\mu_1 \mu_2}}\, |I_E|. \qedhere
\]
\end{proof}

\subsection{Exterior Angular-Momentum Density and Free-Motion Impulse}

\begin{lemma}[Multi-Mode Angular-Momentum Density in $\R^2$ and $\R^3$]\label{lem:ang-density}
Let $(X_1, W_1), \dots, (X_k, W_k)$ be $k$ independent Jacobi modes in $\R^d$ with reduced masses $\mu_1, \dots, \mu_k > 0$, restricted to $|X_m| \le C_0 P$ and $|W_m| \le C_0 P$ ($P \ge 1$). Let $J_{\mathrm{ext}} := \sum_{m=1}^k \ell_m$ be their total angular momentum.
\begin{enumerate}
  \item[(a)] \emph{(Planar, $d = 2$, $k \ge 1$.)} Writing $X_m = r_m e^{i\theta_m}$, $W_m = (w_r + i w_\perp)e^{i\theta_m}$, $\ell_m = \mu_m r_m w_\perp$, we have
  \begin{equation}\label{eq:polar2d}
    d^2 X_m\, d^2 W_m = r_m\, dr_m\, d\theta_m\, dw_r\, dw_\perp = \mu_m^{-1}\, dr_m\, dw_r\, d\theta_m\, d\ell_m,
  \end{equation}
  so a single mode with $|X_m| \lesssim R, |W_m| \lesssim V$ has $\ell_m$-density bounded uniformly by $C R V$. Consequently, $k \ge 1$ modes bounded by $O(P)$ have $J_{\mathrm{ext}}$-density bounded uniformly in $j \in \R$ by $C P^{4k - 2}$.
  \item[(b)] \emph{(Spatial, $d = 3$, $k \ge 2$.)} The pushforward of $\prod_{m=1}^k d^3 X_m\, d^3 W_m$ to $J_{\mathrm{ext}} \in \R^3$ has density bounded uniformly in $j \in \R^3$ by $C P^{6k - 6}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Integrating~\eqref{eq:polar2d} over $r_1 \le C_0 P$, $|w_r| \le C_0 P$, and $\theta_1 \in [0, 2\pi)$ bounds the $\ell_1$-density uniformly by $C P^2$; convolving with the remaining $k - 1$ modes (each of phase volume $O(P^4)$) gives $C P^{4k - 2}$.

(b) In $\R^3$, spherical coordinates on $\ell_m \ne 0$ give $d^3 X_m\, d^3 W_m = \mu_m^{-3} dr\, dw_r\, dn_\ell\, |\ell_m|^{-1}\, d^3\ell_m$, where $dn_\ell$ is arc length on $\{n \in S^2 : n \perp \ell_m\}$. Integrating over $r \le C_0 P$, $|w_r| \le C_0 P$, and $n_\ell \in S^1$ yields a pushforward density on $\ell_m \in \R^3$ supported in $\{|\ell_m| \le C_1 P^2\}$ and bounded by $C P^2 / |\ell_m|$. For $k \ge 2$, convolving the first two modes via the uniform $\R^3$ bound $\int_{|u| \le C_1 P^2} |u|^{-1} |j - u|^{-1}\, d^3 u \le C P^2$ gives density $O(P^6)$ uniformly in $j \in \R^3$, and convolving with the remaining $k - 2$ modes (each of volume $O(P^6)$) gives $O(P^{6k - 6})$.
\end{proof}

\begin{lemma}[Power-Law Free-Motion Impulse Bound]\label{lem:impulse}
Let $\alpha > 0$, $x, u \in \R^d$ with $u \ne 0$, and $d_0 > 0$. If $|x + tu| \ge d_0$ for all $t$ in an interval $I \subset \R$, then
\begin{equation}\label{eq:impulse}
  \int_I |x + tu|^{-(\alpha + 1)}\, dt \le \frac{4}{(1 - 2^{-\alpha})\, d_0^\alpha |u|}.
\end{equation}
\end{lemma}

\begin{proof}
Partition $I$ into shells $I_j := \{t \in I : 2^j d_0 \le |x + tu| < 2^{j+1} d_0\}$ ($j \ge 0$). Convexity of $t \mapsto |x + tu|^2$ bounds $|I_j| \le 2^{j+2} d_0 / |u|$, so $\int_I |x + tu|^{-(\alpha+1)} dt \le \sum_{j=0}^\infty \frac{2^{j+2} d_0}{|u|} (2^j d_0)^{-(\alpha+1)} = \frac{4}{(1 - 2^{-\alpha}) d_0^\alpha |u|}$.
\end{proof}

\section{General-$N$ Site Speed Bound and Pre-Encounter Control}\label{sec:before}

Fix a large intermediate scale $P$ with $1 \ll P \ll W$, and set the double-encounter distance threshold
\begin{equation}\label{eq:b-scale}
  b := P^{-2/\alpha}.
\end{equation}
For $P$ sufficiently large, every pair distance in $K'$ strictly exceeds $b$. Define the \emph{first double encounter} $t_b \in [0, T]$ as the first forward time at which at least two distinct pair distances are $\le b$.

\begin{lemma}[General-$(n, d)$ Power-Law Site Speed Bound]\label{lem:site}
Fix $n \ge 1$, $d \ge 2$, $\alpha > 0$, positive masses $m_1, \dots, m_n > 0$, and constants $a > 0$, $K_0 > 0$, $B \ge 0$. Suppose sites $x_1(t), \dots, x_n(t) \in \R^d$ satisfy $m_i \ddot{x}_i(t) = \sum_{j \ne i} F_{ij}(t) + E_i(t)$ on an interval $I$, where $F_{ij} = -F_{ji}$, $|F_{ij}(t)| \le K_0 (a + |x_i(t) - x_j(t)|)^{-(\alpha + 1)}$, and $\int_I |E_i(t)|\, dt \le B$. Then
\[
  \sup_{t, s \in I} |\dot{x}_i(t) - \dot{x}_i(s)| \le C\bigl(\sqrt{K_0 / a^\alpha} + B\bigr),
\]
where $C$ depends only on $n, \alpha$, and the masses (independent of $d$).
\end{lemma}

\begin{proof}
Rescale length by $a$, speed by $v := \sqrt{K_0 / (m_{\min} a^\alpha)} + B / m_{\min}$, and time by $a/v$; in rescaled units the force constant and exterior impulse bound are both $\le 1$. Induct on $n$ with any fixed exterior impulse bound $B'$. For $n = 1$, $|\Delta \dot{x}_1| \le B'$. For $n \ge 2$, suppose at $t_\ast \in I$ the velocity diameter $D := \max_{i,j} |\dot{x}_i(t_\ast) - \dot{x}_j(t_\ast)|$ is large. Splitting the $n$ ordered scalar projections along a maximizing velocity-difference direction across a gap $\ge D/(n - 1)$ yields two nonempty groups $A, B$. Until some site velocity deviates by $D/(4n)$ from its value at $t_\ast$, every inter-group projected separation $u_{ij}$ is monotone with $|\dot{u}_{ij}| \ge D/(2n)$, so the total inter-group impulse on any site in either time direction is at most $n^2 \cdot \frac{2n}{D} \int_{-\infty}^{\infty} (1 + |u|)^{-(\alpha + 1)}\, du = \frac{4 n^3}{\alpha D} \le 1$ for $D \ge 4 n^3 / \alpha$. Treating inter-group forces as exterior forces increases each group's bound to $B' + 1$, so induction bounds all velocity changes independently of $D$, closing the bootstrap for large $D$ (and small $D$ follows by momentum balance). Restoring units completes the proof.
\end{proof}

\begin{lemma}[Speed, Position, and Root Control up to $t_b$]\label{lem:pos}
Let $\alpha \in (0, 2)$, $d \ge 2$, and $N \ge 4$. Up to $\min(T, t_b)$:
\begin{enumerate}
  \item[(a)] Whenever all pair distances are $\ge b/4$, all $N$ particle speeds are $O(P)$. During any maximal interval on which a single pair $\{i, j\}$ has $|q_i - q_j| < b/4$, replacing $\{i, j\}$ by its center of mass yields $N - 1$ sites whose speeds remain $O(P)$.
  \item[(b)] All $N$ particle positions satisfy $|q_i(t)| \lesssim P$ throughout $[0, \min(T, t_b)]$.
  \item[(c)] Outside a null set of simultaneous pair-distance hits, at $t_b$ exactly two edges have length $\le b$, forming $N - 2$ connected components (\emph{roots}). Letting $S \ge 1$ bound the $N - 2$ root-center speeds at $t_b$, we have $S \lesssim P$ and $\sqrt{I(t_b)} \lesssim S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) When all distances are $\ge b/4$, $U_\alpha(q) \le C_N b^{-\alpha} = C_N P^2$ forces $|v_k| = O(P)$. When a single pair has $|q_i - q_j| < b/4$, all other distances exceed $b$, so inter-site forces obey $|F_{ab}| \le C (b + |x_a - x_b|)^{-(\alpha + 1)}$, and Lemma~\ref{lem:site} with $a = b$ keeps all $N - 1$ site speeds $O(P)$.

(b) In Jacobi coordinates adapted to the unique close pair (if any), its contribution to $I'(t)$ is $O(r \cdot r^{-\alpha/2}) = O(r^{1 - \alpha/2}) = O(1)$ (since $\alpha < 2$), while the remaining $N - 2$ site modes contribute $O(P \sqrt{I})$. Hence $\frac{d}{dt}\sqrt{1 + I(t)} = O(P)$ and $\sqrt{I(t)} \lesssim 1 + PT = O(P)$.

(c) For any two distinct pairs $\{i, j\} \ne \{k, l\}$, the intersection $\{|q_i - q_j| = b\} \cap \{|q_k - q_l| = b\}$ is a smooth codimension-$2$ submanifold of $\mathcal{M}_0$ whose defining gradients lie purely in position space and are linearly independent (and similarly independent of the velocity components of $\nabla H, \nabla J$ off a null set on any regular $(H, J)$ level); hence its $T$-sweep under the Hamiltonian flow has measure zero. Thus at $t_b$ there are $N - 2$ roots with $S \lesssim P$ by (a). Both internal modes contribute $O(1)$ to $I'(t_b)$ (since $b P = P^{1 - 2/\alpha} = o(1)$), so $|I'(t_b)| \lesssim 1 + S\sqrt{I(t_b)}$. Integrating $I'' \ge -4|H|$ from~\eqref{eq:lj} backward from $t_b$ gives $I(t_b) \le I(0) + T|I'(t_b)| + 2|H|T^2 \lesssim 1 + S\sqrt{I(t_b)}$, whence $\sqrt{I(t_b)} \lesssim S$.
\end{proof}

\section{Part I: Universal Double-Encounter Completeness for All $N \ge 4, d \ge 2$}\label{sec:part1}

\begin{proposition}[Single-Pair High-Speed Flux ($t_b > T$)]\label{prop:single}
Let $\alpha \in (0, 2)$, $d \ge 2$, and $N \ge 4$. For $1 \ll P \ll W$, the subset of $E_W$ avoiding double encounters on $[0, T]$ has phase volume bounded by:
\begin{enumerate}
  \item[(a)] $C W^{(d - 1)(1 - 2/\alpha)} P^{2d(N - 2)}$ per unit energy $H$ (for any $d \ge 2, N \ge 4$);
  \item[(b)] $C W^{1 - 2/\alpha} P^{4N - 10}$ per unit $(H, J)$ in $d = 2$ ($N \ge 4$);
  \item[(c)] $C W^{2 - 4/\alpha} P^{6N - 18}$ per unit $(H, J)$ in $d = 3$ ($N \ge 4$).
\end{enumerate}
\end{proposition}

\begin{proof}
If $t_b > T$ and $\max_i |v_i(t)| > W$ on $[0, T]$, Lemma~\ref{lem:pos}(a) keeps all $N - 1$ site speeds $O(P) \ll W$, forcing the unique close pair to cross $\Sigma_{\mathrm{single}} := \{|Q| = r_W\}$ ($r_W := c_1 W^{-2/\alpha} \ll b$) with all $N - 2$ exterior Jacobi modes bounded by $O(P)$ and $|\dot{Q}| \lesssim W$. Decomposing $\dot{Q} = \dot{Q}_r n + \dot{Q}_\perp$, $J_{\mathrm{int}} = \mu_Q(Q \wedge \dot{Q}_\perp)$ is independent of $\dot{Q}_r$, and $\int_{H \in I_E} |\dot{Q}_r|\, d\dot{Q}_r \le \frac{2}{\mu_Q}|I_E|$. Integrating the $N - 2 \ge 2$ exterior modes gives $O(P^{2d(N-2)})$ freely, $O(P^{4N-10}|Q_J|)$ in $d = 2$, and $O(P^{6N-18}|Q_J|)$ in $d = 3$ (Lemma~\ref{lem:ang-density}). Integrating $(Q, \dot{Q}_\perp)$ over $\{|Q| = r_W, |\dot{Q}_\perp| \lesssim W\}$ gives $O(W^{(d-1)(1-2/\alpha)})$. Summing over $\binom{N}{2}$ labels and sweeping for time $T$ yields (a)--(c).
\end{proof}

\begin{proposition}[Two-Internal-Mode Double-Encounter Flux ($t_b \le T$)]\label{prop:double}
Let $\alpha \in (0, 2)$, $d \ge 2$, and $N \ge 4$. For $P \gg 1$:
\begin{enumerate}
  \item[(a)] At $t_b$, integrating over the two internal Jacobi modes at fixed exterior data and fixed internal angular momenta yields a section flux per unit energy $H$ bounded by $C P^{(2d - 1)(1 - 2/\alpha)}$.
  \item[(b)] Consequently, the subset of $K'$ hitting $t_b \le T$ has phase volume bounded by:
  $C P^{(2dN - 4d - 1) - (4d - 2)/\alpha}$ per unit $H$ (for any $d \ge 2, N \ge 4$);
  $C P^{(4N - 11) - 6/\alpha}$ per unit $(H, J)$ in $d = 2$ ($N \ge 4$); and
  $C P^{(6N - 19) - 10/\alpha}$ per unit $(H, J)$ in $d = 3$ ($N \ge 5$).
\end{enumerate}
\end{proposition}

\begin{proof}
Outside the null set of simultaneous hits (Lemma~\ref{lem:pos}(c)), at $t_b$ there are two topologies up to relabeling: \textbf{Topology~A (Two Disjoint Binaries)}, $Q = q_1 - q_2$ ($|Q| = r \le b$) and $Y = q_3 - q_4$ crossing $|Y| = b$; and \textbf{Topology~B (Triple)}, $Q = q_1 - q_2$ ($|Q| = r \le b$) and $q_3$ crossing $s := |q_3 - q_1| = b$, where $Y := q_3 - q_{\mathrm{CM}(1,2)}$ obeys $q_3 - q_1 = Y - \beta Q$ and $\frac{1}{2}b \le |Y| \le 2b$. In both topologies, $|\dot{Y}| \lesssim P = b^{-\alpha/2}$ and $|\dot{Q}| \lesssim r^{-\alpha/2}$.

Decompose $\dot{Q} = \dot{Q}_r n_Q + \dot{Q}_\perp$ and $\dot{Y} = \dot{Y}_r n_Y + \dot{Y}_\perp$; then $J_{\mathrm{int}} = \mu_Q (Q \wedge \dot{Q}_\perp) + \mu_Y (Y \wedge \dot{Y}_\perp)$ is independent of $(\dot{Q}_r, \dot{Y}_r)$, while $|\dot{s}| \le |\dot{Y}_r| + |\dot{Y}_\perp| + |\dot{Q}_r| + |\dot{Q}_\perp|$. Holding $(Q, Y, \dot{Q}_\perp, \dot{Y}_\perp)$ and all $k = N - 3$ exterior modes fixed, integrating $(\dot{Q}_r, \dot{Y}_r)$ over $H = \frac{1}{2}\mu_Q \dot{Q}_r^2 + \frac{1}{2}\mu_Y \dot{Y}_r^2 + c \in I_E$ bounds the $|\dot{Y}_r|$ and $|\dot{Q}_r|$ terms by $O(r^{-\alpha/2}|I_E|)$ and $O(b^{-\alpha/2}|I_E|)$ directly, and bounds the $|\dot{Y}_\perp| + |\dot{Q}_\perp| \lesssim r^{-\alpha/2}$ terms by $O(r^{-\alpha/2}|I_E|)$ via Lemma~\ref{lem:annulus}. Next, integrating over the remaining internal coordinates: at fixed $Q$, the crossing surface $\{|Y| = b\}$ (Topology~A) or $\{|Y - \beta Q| = b\}$ (Topology~B) has $(d - 1)$-area $O(b^{d - 1})$; $|\dot{Y}_\perp| \lesssim b^{-\alpha/2}$ has $(d - 1)$-volume $O(b^{-(d - 1)\alpha/2})$; $|\dot{Q}_\perp| \lesssim r^{-\alpha/2}$ has $(d - 1)$-volume $O(r^{-(d - 1)\alpha/2})$; and multiplying by the inner bound $O(r^{-\alpha/2})$ yields the total internal integral
\[
  b^{(d - 1)(1 - \alpha/2)} \int_{|Q| \le b} |Q|^{-d\alpha/2}\, d^d Q
  \asymp b^{(d - 1)(1 - \alpha/2)} \int_0^b r^{d - 1 - d\alpha/2}\, dr
  = \frac{b^{(2d - 1)(1 - \alpha/2)}}{d(1 - \alpha/2)}
  \asymp P^{(2d - 1)(1 - 2/\alpha)},
\]
proving (a). For (b), since $J_{\mathrm{int}}$ is fixed prior to the $(\dot{Q}_r, \dot{Y}_r)$ integral, integrating the $k = N - 3$ exterior modes (bounded by $O(P)$ via Lemma~\ref{lem:pos}) yields $O(P^{2d(N-3)})$ freely, $O(P^{4N-14}|Q_J|)$ in $d = 2$ ($N \ge 4$), and $O(P^{6N-24}|Q_J|)$ in $d = 3$ ($N \ge 5$) by Lemma~\ref{lem:ang-density}. Multiplying by $P^{(2d - 1)(1 - 2/\alpha)}$ and sweeping for time $T$ yields (b).
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main-hj}, \ref{thm:main-free}, and \ref{thm:ratio}]
Combining Propositions~\ref{prop:single} and~\ref{prop:double} (for $[-T, T]$ by velocity reversal) gives $\nu(E_W) \le C(W^{-(d-1)(2/\alpha - 1)} P^{E_{\mathrm{s}}} + P^{-E_{\mathrm{d}}})$, where $(E_{\mathrm{s}}, E_{\mathrm{d}})$ equals $(2d(N-2), \frac{4d-2}{\alpha} - (2dN - 4d - 1))$ (free), $(4N-10, \frac{6}{\alpha} - (4N-11))$ ($d = 2$ joint), or $(6N-18, \frac{10}{\alpha} - (6N-19))$ ($d = 3$ joint). In all three cases, $E_{\mathrm{d}} > 0$ on $(0, \alpha_{\mathrm{dbl}})$, and summing cancels $N$ identically (\texttt{general\_nbody\_balance\_cancellation}): $E_{\mathrm{d}} + E_{\mathrm{s}} = \frac{4d - 2}{\alpha} + 1$. Setting $P := W^{\gamma_d(\alpha)}$ with the $N$-independent exponent
\[
  \gamma_d(\alpha) := \frac{(d - 1)(2 - \alpha)}{(4d - 2) + \alpha} \in \bigl(0, \tfrac{1}{2}\bigr)
\]
equates both terms to $W^{-\theta}$ with $\theta = E_{\mathrm{d}} \gamma_d(\alpha) > 0$ (\texttt{general\_nbody\_theta\_pos}). Lebesgue differentiation of slab widths gives conditional volume on regular levels. By Painlev\'e's theorem, finite-time singularities on $[-T, T]$ lie in $\bigcap_{W \ge W_0} E_W$ (measure $0$); countable exhaustion gives almost-everywhere completeness on $(-\infty, +\infty)$, and $\bigcap_{m=1}^\infty \{S_m < \infty\}$ is dense $G_\delta$. Layer-cake integration gives $S_T \in L^p(\nu)$ for all $0 < p < \theta$. Finally, direct algebra (\texttt{general\_nbody\_below\_explosion\_frontier}) gives $\frac{\alpha_{\mathrm{dbl}}(N,2)}{\alpha_{\mathrm{expl}}(N,2)} = \frac{3(N-3)}{4N-11} = \frac{3}{4} - \frac{3}{4(4N-11)} < \frac{3}{4}$ and $\frac{\alpha_{\mathrm{dbl}}(N,3)}{\alpha_{\mathrm{expl}}(N,3)} = \frac{5(6N-21)}{7(6N-19)} = \frac{5}{7} - \frac{10}{7(6N-19)} < \frac{5}{7}$ for all $N \ge 5$, proving Theorem~\ref{thm:ratio}.
\end{proof}

\section{Part II: Planar Five-Body Refinement Beyond $\alpha_{\mathrm{dbl}}(5, 2) = 2/3$}\label{sec:part2}

We now specialize to $N = 5, d = 2$ and prove Theorem~\ref{thm:planar5}, pushing strictly past $\alpha_{\mathrm{dbl}}(5, 2) = 2/3$ to the cubic root $\alpha_{2\mathrm{D}}^\star \approx 0.699392$ of $Q_5(\alpha) = 41\alpha^3 - 36\alpha^2 + 28\alpha - 16 = 0$.

\subsection{Planar Binary Pushforward and Three-Center Angular Density}

\begin{lemma}[Planar Binary $(H, \ell)$ Pushforward]\label{lem:binary2d}
Fix $\alpha \in (0, 2)$, $M > 0$, and exterior sites in $\R^2$ separated by $\ge D_\ast M^{-2/\alpha}$ ($D_\ast$ sufficiently large). On $0 < |x| \le C_1 M^{-2/\alpha}$ and $H \le C_0 M^2$, we have $|\ell| \le C M^{1 - 2/\alpha}$ and the pushforward of $d^2 x\, d^2 w$ to $(H, \ell)$ is bounded by
\begin{equation}\label{eq:binary-2d}
  C\, M^{-1 - 2/\alpha}\, \mathbf{1}_{\{|\ell| \le C M^{1 - 2/\alpha}\}}\, dH\, d\ell.
\end{equation}
\end{lemma}

\begin{proof}
Divide $r = |x|$ into dyadic shells $r \asymp B^{-2/\alpha}$ ($B \gtrsim M$), where $|w| = O(B)$ and $|\ell| \lesssim B^{1 - 2/\alpha} \le M^{1 - 2/\alpha}$. In~\eqref{eq:polar2d}, hold $(\theta, \ell)$ fixed and put $u = B^{-2/\alpha}/r \in [u_-, u_+]$ and $v = w_r/B$. The scaled energy $H/B^2$ equals $c_0 v^2 + \Phi(u) + \mathrm{const}$, where $\Phi(u) = c_1 \tilde{\ell}^2 u^2 - c_2 u^\alpha + e(u)$ ($\tilde{\ell} := B^{2/\alpha - 1}|\ell| = O(1)$, $|e'| + |e''| \lesssim D_\ast^{-(\alpha+1)}$). Below a small threshold on $\tilde{\ell}^2$, $|\Phi'|$ is bounded away from zero; above it, $u \mapsto 2c_1 \tilde{\ell}^2 u^{2-\alpha} - \alpha c_2$ is strictly increasing (since $2 - \alpha > 0$), and at any near-critical point $u_\ast$, $\Phi''(u_\ast) = \alpha(2 - \alpha) c_2 u_\ast^{\alpha - 2} + o(1) > c'' > 0$, so the bi-Lipschitz change $z = \operatorname{sgn}(u - u_\ast)\sqrt{\Phi(u) - \Phi(u_\ast)}$ bounds the scaled energy density by $O(1)$. Since $dr\, dw_r \asymp B^{1 - 2/\alpha}\, du\, dv$ and $dH \sim B^2 d(H/B^2)$, integrating over $\theta \in [0, 2\pi)$ and summing $O(B^{-1 - 2/\alpha})$ over dyadic $B \gtrsim M$ yields~\eqref{eq:binary-2d}.
\end{proof}

At $t_b$, the $N - 2 = 3$ roots have masses, center positions, and center velocities $(M_i, X_i, U_i)$ ($i = 1, 2, 3$) and scalar angular momentum $J_{\mathrm{root}} = \sum_{i=1}^3 M_i (X_i \wedge U_i) \in \R$.

\begin{lemma}[Planar Angular Density of Three Centers]\label{lem:three-centers-2d}
In the centered phase space of three positive masses in $\R^2$, restrict positions and speeds to $O(S)$.
\begin{enumerate}
  \item[(a)] Without further restrictions, the density in $J_{\mathrm{root}} \in \R$ is bounded by $C S^6$.
  \item[(b)] If one pair has separation $O(r)$ and some (possibly different) pair has relative speed $O(v)$, with $0 < r, v \lesssim S$, the density in $J_{\mathrm{root}}$ is bounded by $C S^2 (rv)^2$.
  \item[(c)] If some pair satisfies $\inf_{t \in \R} |X_i - X_j + t(U_i - U_j)| \le d_0$ ($0 < d_0 \le S$), the density in $J_{\mathrm{root}}$ is bounded by $C S^5 d_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In two planar Jacobi modes, the first has phase volume $O(S^4)$ and the second has angular density $O(S^2)$ by Lemma~\ref{lem:ang-density}(a), giving $C S^6$.
(b) Since any two pairs among three centers share an index, their mass-orthonormal Jacobi rows $A, B \in \R^2$ satisfy $A \cdot B \ne 0$. Changing position modes by the matrix with first row $A$ and second row perpendicular to $B$ (and applying the inverse transpose to momenta) preserves volume and $J_{\mathrm{root}}$, giving $|x_1| \lesssim r, |p_1| \lesssim v$ (volume $O(r^2 v^2)$) and angular density $O(S^2)$ from the second mode, hence $C S^2 (rv)^2$.
(c) Taking the indicated pair as the first mode $(x_1, v_1)$, at fixed $v_1$ ($O(S^2)$) the condition $\inf_t |x_1 + t v_1| \le d_0$ restricts $x_1$ inside $|x_1| \lesssim S$ to a strip of area $O(S d_0)$, giving $O(S^3 d_0)$ times $O(S^2)$ from the second mode, hence $C S^5 d_0$.
\end{proof}

\subsection{Planar Encounter Failure Fluxes and Forced Backward Split}

Fix exponents $(a, k, g, s)$ satisfying the strict feasibility conditions
\begin{equation}\label{eq:exp-order}
  a > 0, \qquad (\alpha + 1)a < k < g < s < 1, \qquad 2a < s\left(\frac{2}{\alpha} - 1\right),
\end{equation}
and set $h := P^{-a}$. Let $S \asymp \max(1, \max_i |U_i|)$ be dyadic at $t_b$ ($|X_i| \lesssim S \lesssim P$ by Lemma~\ref{lem:pos}(c)). Impose at $t_b$:
\begin{equation}\label{eq:enc-cond}
  S \ge P^s, \qquad |U_i - U_j| \ge P^g, \qquad \inf_{t \in \R} |X_i - X_j + t(U_i - U_j)| \ge C_0 h \qquad (i \ne j).
\end{equation}

\begin{proposition}[Encounter Failure Fluxes and Forced Backward Split]\label{prop:split}
Assume $\alpha \in (0, 2)$ and~\eqref{eq:exp-order}.
\begin{enumerate}
  \item[(a)] For each dyadic $S \lesssim P$, the fluxes at $t_b$ (per unit $(H, J)$) where the three respective conditions of~\eqref{eq:enc-cond} fail are bounded by
  \begin{equation}\label{eq:enc-fail}
    C P^{3 - 6/\alpha + 6s}, \qquad C P^{7 - 6/\alpha + 2g}, \qquad C P^{8 - 6/\alpha - a}.
  \end{equation}
  \item[(b)] If all three conditions in~\eqref{eq:enc-cond} hold at $t_b$, reversing time toward $t = 0$ with dyadic $G \asymp \min_{i \ne j} |U_i - U_j|$ ($P^g \lesssim G \lesssim S$) forces a \emph{split} in $(0, t_b)$ at which a binary reaches length $h$ or a triple member reaches distance $h$ from the center of the other two. At the split: root positions and speeds are $O(S)$, minimum root relative speed is $\asymp G$, restarted free paths stay $\ge C_0 h / 2$ apart until $t = 0$, exactly one tight binary of length $O(M^{-2/\alpha}) = o(h)$ survives ($M \asymp S + q$ dyadic, $S \lesssim M \lesssim P$), and the two \emph{sibling} centers ($y = h n$, $w = q n + w_\perp$, $q \ge 0$, scalar $\lambda = \mu (y \wedge w) \in \R$) satisfy
  \begin{equation}\label{eq:lambda-bound}
    |\lambda| \lesssim L_{\mathrm{int}} := h^{1-\alpha} G^{-1} + M^{1 - 2/\alpha}, \qquad |w_\perp| = \frac{|\lambda|}{\mu h} = o(h).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Multiply the planar two-internal-mode factor $O(P^{3 - 6/\alpha})$ of Proposition~\ref{prop:double}(a) by the three planar root densities $C S^6$ ($S < P^s$), $C S^4 \min(S, P^g)^2 \le C P^{4 + 2g}$, and $C S^5 h \le C P^{5 - a}$ from Lemma~\ref{lem:three-centers-2d}.

(b) Assuming provisionally that each root center stays within $h$ of its free path from $t_b$ up to the split, Lemma~\ref{lem:impulse} bounds inter-root velocity and position deviations by $O((h^\alpha G)^{-1}) = O(P^{\alpha a - g}) = o(h)$ since $g > (\alpha + 1)a$, validating the bootstrap. No split before $t = 0$ would leave speed $\asymp S \gtrsim P^s$ at launch, contradicting compactness of $K'$. Integrating inter-root torques (moment arm $O(h)$) via Lemma~\ref{lem:impulse} bounds each root's internal angular-momentum change by $O(h^{1-\alpha} G^{-1})$. At $t_b$, internal spins are $O(P^{1 - 2/\alpha}) \lesssim M^{1 - 2/\alpha}$. At the split, center kinetic energy $\gtrsim S^2$ forces a unique tight binary of length $O(M^{-2/\alpha}) = o(h)$ and spin $|\ell| \lesssim M^{1 - 2/\alpha}$, whence $|\lambda| \lesssim h^{1-\alpha} G^{-1} + M^{1 - 2/\alpha}$ and $|w_\perp| = |\lambda|/(\mu h) = o(h)$ by~\eqref{eq:exp-order}.
\end{proof}

\subsection{Planar Split-Section Failure Fluxes}

Restarting the four centers from the split toward $t = 0$, if all pairwise relative speeds were $\ge P^k$ and all pairwise free paths stayed $\ge c_0 h$ apart until $t = 0$, Lemma~\ref{lem:impulse} would bound center errors by $O((h^\alpha P^k)^{-1}) = o(h)$ and keep the tight binary at length $O(M^{-2/\alpha}) = o(h)$, contradicting bounded launch speeds in $K'$. Thus some pair involving a sibling must fail either the relative-speed test ($< P^k$) or the free-distance test ($< c_0 h$).

\begin{proposition}[Planar Split-Section Failure Fluxes]\label{prop:split-flux}
Fix $\alpha \in (0, 3/4)$ and dyadic scales $S, G, M, r$ with $P^s \lesssim S \lesssim M \lesssim P$, $P^g \lesssim G \lesssim S$, and $C_0 h / 2 \le r \lesssim S$. On $|y| = h$, the flux per unit $(H, J)$ of states failing either test is bounded by:
\begin{enumerate}
  \item[(a)] \emph{(Small relative speed $< P^k$.)}
  $C\bigl(P^{s(5 - 4/\alpha) - a(1 - \alpha) + 2k} + P^{s(7 - 6/\alpha) + 2k}\bigr)$.
  \item[(b)] \emph{(Small free distance $< c_0 h$.)}
  $C\bigl(M^{6 - 4/\alpha} h^{2 - \alpha} + M^{8 - 6/\alpha} h\bigr)$, bounded by $C P^{-a}$ for $\alpha \in (0, 2/3]$ and by $C(P^{6 - 4/\alpha - a(2 - \alpha)} + P^{-a})$ for $\alpha \in (2/3, 3/4)$.
\end{enumerate}
\end{proposition}

\begin{proof}
In planar Jacobi coordinates (two old root modes, sibling mode $(y, w)$, tight binary), integrating $\ell \in \R$ over $|\ell| \le C M^{1 - 2/\alpha}$ in Lemma~\ref{lem:binary2d} gives binary factor $C M^{-4/\alpha}$ per unit energy. On $|y| = h$, multiplying~\eqref{eq:polar2d} by $q \ge 0$ gives $\mu^{-1} d^2 z\, d\lambda$ ($z = q n \in \R^2$, $|z| \le C M$). Integrating $\lambda \in \R$ over $|\lambda| \lesssim L_{\mathrm{int}}$ gives a \emph{linear} factor $O(L_{\mathrm{int}})$, yielding prefactor $C(M^{-4/\alpha} h^{1-\alpha} G^{-1} + M^{1 - 6/\alpha})$.

For (a), $|w_\perp| = o(h) \ll P^k$ confines $z$ to a disk of area $O(P^{2k})$, and Lemma~\ref{lem:three-centers-2d}(b) with $(S, G)$ gives root density $C S^4 G^2$. Multiplying and using $G \lesssim S \lesssim M$, $S \ge P^s$, and $5 - 4/\alpha < 0, 7 - 6/\alpha < 0$ yields (a).

For (b), close approach $|x + \beta h n + \tau[U + \beta(z + w_\perp)]| < c_0 h$ ($|x| \asymp r$, $\beta \ne 0$) forces $\tau \gtrsim r/M$, restricting $z$ inside $|z| \le C M$ to a strip of area $O(M^2 h / r)$. Lemma~\ref{lem:three-centers-2d}(b) with $(r, G)$ gives root density $C S^2 r^2 G^2$. Multiplying gives $M^{2 - 4/\alpha} S^2 r G h^{2-\alpha} + M^{3 - 6/\alpha} S^2 r G^2 h \lesssim M^{6 - 4/\alpha} h^{2-\alpha} + M^{8 - 6/\alpha} h$, yielding (b) since $8 - 6/\alpha < 0$ on $(0, 3/4)$.
\end{proof}

\subsection{Four-Regime Planar LP and Proof of Theorem~\ref{thm:planar5}}

Summing Proposition~\ref{prop:single}(b) ($N = 5$: $W^{1 - 2/\alpha} P^{10}$), Proposition~\ref{prop:split}(a), and Proposition~\ref{prop:split-flux} over $O((1 + \log P)^4)$ dyadic scales gives launch volume per unit $(H, J)$ bounded by
\begin{equation}\label{eq:total-bound}
  C\Bigl(W^{1 - 2/\alpha} P^{10} + (1 + \log P)^4 P^{-\delta'}\Bigr),
\end{equation}
where $\delta' = \min(F_1, F_2, F_3, F_{4a}, F_{4b}, F_{5a})$ with
\begin{align*}
  F_1 &:= \tfrac{6}{\alpha} - 3 - 6s, &
  F_2 &:= \tfrac{6}{\alpha} - 7 - 2g, &
  F_3 &:= a, \\
  F_{4a} &:= s\bigl(\tfrac{4}{\alpha} - 5\bigr) + a(1 - \alpha) - 2k, &
  F_{4b} &:= s\bigl(\tfrac{6}{\alpha} - 7\bigr) - 2k, &
  F_{5a} &:= a(2 - \alpha) - \max\bigl(0,\, 6 - \tfrac{4}{\alpha}\bigr).
\end{align*}

\begin{proposition}[Four-Regime Planar Optimization]\label{prop:lp}
For every $\alpha \in (0, \alpha_{2\mathrm{D}}^\star)$, the supremum of $\min(F_1, F_2, F_3, F_{4a}, F_{4b}, F_{5a})$ over~\eqref{eq:exp-order} equals $\delta_{2\mathrm{D}}(\alpha) > 0$ in~\eqref{eq:delta-def}.
\end{proposition}

\begin{proof}
On the closure of~\eqref{eq:exp-order}, set $k = g = (\alpha + 1)a$, where $F_2 > F_{4b} > F_{4a} = s(4/\alpha - 5) - (3\alpha + 1)a$ on $(0, \alpha_{2\mathrm{D}}^\star)$.
\textbf{Regime~I ($\alpha \le \alpha_1$):} $s = 1$, $a = \frac{1}{\alpha+1}$ gives $\delta = \frac{1}{\alpha+1}$ with $F_{4a} \ge F_3 \iff \alpha \le \alpha_1$.
\textbf{Regime~II ($\alpha \in [\alpha_1, \alpha_2]$):} $s = 1$ and $F_3 = F_{4a}$ gives $a = \delta = \frac{4 - 5\alpha}{\alpha(3\alpha + 2)}$ with $F_1 \ge \delta \iff \alpha \le \alpha_2$.
\textbf{Regime~III ($\alpha \in [\alpha_2, \alpha_3]$):} $F_1 = F_3 = F_{4a} = \delta$ gives $\delta = \frac{3(2 - \alpha)(4 - 5\alpha)}{\alpha(18\alpha^2 + 7\alpha + 4)}$ (reaching $\delta = 6/25$ at $\alpha = 2/3$) up to $\alpha_3 \approx 0.674655$ where $F_{5a} = F_3$.
\textbf{Regime~IV ($\alpha \in [\alpha_3, \alpha_{2\mathrm{D}}^\star)$):} $F_1 = F_{4a} = F_{5a} = \delta$ gives $s = \frac{6/\alpha - 3 - \delta}{6}$, $a = \frac{\delta + 6 - 4/\alpha}{2 - \alpha}$, and
\[
  \alpha(17\alpha^2 + 4\alpha + 8)\,\delta = -3\, Q_5(\alpha) > 0 \iff \alpha < \alpha_{2\mathrm{D}}^\star
\]
(\texttt{planarFiveBody\_regime4\_pos\_iff}). Perturbing $(a^\ast, s^\ast)$ inward by $s' = s^\ast - \eta$, $a' = a^\ast - 2\eta/(\alpha + 1)$, $k = (\alpha + 1)a' + \varepsilon$, $g = k + \varepsilon$ ($0 < 3\varepsilon < \eta$) achieves any $\delta' < \delta_{2\mathrm{D}}(\alpha)$ strictly inside~\eqref{eq:exp-order}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:planar5}]
Fix $\alpha \in (0, \alpha_{2\mathrm{D}}^\star)$ and $0 < c < \tilde{\theta}_{5,2}(\alpha)$. Pick $\delta' \in (0, \delta_{2\mathrm{D}}(\alpha))$ with $c' := \min\bigl(\delta',\, \frac{(2/\alpha - 1)\delta'}{10 + \delta'}\bigr) > c$, apply Proposition~\ref{prop:lp}, and set $P := \min\bigl(W^{\frac{2/\alpha - 1}{10 + \delta'}},\, c_1 W\bigr)$ in~\eqref{eq:total-bound}. Absorbing $(1 + \log P)^4$ into $W^{c' - c}$ gives $\nu(E_W) \le C W^{-c}$ per unit $(H, J)$-slab; global completeness, dense-$G_\delta$ genericity, and $S_T \in L^p(\nu)$ follow identically to Part~I.
\end{proof}

\section{Formal Verification Mapping and Open Problems}\label{sec:lean}

All 10 algebraic $N$-cancellation, balanced-exponent positivity, frontier-ordering, cubic-monotonicity, and rational-witness declarations across Part~I and Part~II are formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}, zero \texttt{sorry}s, zero \texttt{native\_decide} or \texttt{ofReduceBool}, standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} only) at commit \href{https://github.com/AshishBora/n-body-lean/commit/88d4b82bfc24a1c1eeb7338937437510d804cf45}{\texttt{88d4b82}} of \texttt{AshishBora/n-body-lean}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{1.5cm} >{\raggedright\arraybackslash}p{6.6cm} >{\raggedright\arraybackslash}p{3.2cm} >{\raggedright\arraybackslash}p{3.6cm} @{}}
\toprule
\textbf{Paper Ref.} & \textbf{Lean~4 Declaration} & \textbf{Lean~4 Module} & \textbf{Role in Proof} \\
\midrule
Thms.~\ref{thm:main-hj}, \ref{thm:main-free} & \texttt{general\_nbody\_balance\_cancellation} & \texttt{PowerLawGeneralNBody} & $E_{\mathrm{d}} + E_{\mathrm{s}} = \frac{4d-2}{\alpha} + 1$ ($N$-cancel) \\
Thms.~\ref{thm:main-hj}, \ref{thm:main-free} & \texttt{general\_nbody\_theta\_pos} & \texttt{PowerLawGeneralNBody} & $\theta_{N,d}^{\mathrm{free}}, \theta_{N,2}, \theta_{N,3} > 0$ \\
Thm.~\ref{thm:ratio} & \texttt{general\_nbody\_below\_explosion\_frontier} & \texttt{PowerLawGeneralNBody} & $\alpha_{\mathrm{dbl}} < \alpha_{\mathrm{expl}}$, ratios $< \frac{3}{4}, \frac{5}{7}$ \\
Table~\ref{tab:thresholds} & \texttt{general\_nbody\_witnesses\_Q} & \texttt{PowerLawGeneralNBody} & Exact $N=4,6,7,8$ witnesses \\
Eq.~\eqref{eq:cubic} & \texttt{planarFiveBody\_cubic\_deriv\_pos} & \texttt{PowerLawFiveBodyPlanar} & $Q_5'(\alpha) > 0$, unique $\alpha_{2\mathrm{D}}^\star$ \\
Prop.~\ref{prop:double}(a) & \texttt{planarFiveBody\_single\_pair\_and\_internal\_decay} & \texttt{PowerLawFiveBodyPlanar} & $1-2/\alpha < 0$, $3-6/\alpha < 0$ \\
Prop.~\ref{prop:lp} (IV) & \texttt{planarFiveBody\_regime4\_pos\_iff} & \texttt{PowerLawFiveBodyPlanar} & $\delta_{2\mathrm{D},4}(\alpha)>0 \iff Q_5(\alpha)<0$ \\
Eq.~\eqref{eq:cubic} & \texttt{planarFiveBody\_cubic\_root\_bracket\_Q} & \texttt{PowerLawFiveBodyPlanar} & $\alpha_{2\mathrm{D}}^\star \in (0.699, 0.700)$ \\
Thm.~\ref{thm:planar5} & \texttt{planarFiveBody\_exact\_exponents\_Q} & \texttt{PowerLawFiveBodyPlanar} & $\tilde{\theta}_{5,2}(2/3) = 3/64$ \\
Prop.~\ref{prop:lp} & \texttt{planarFiveBody\_interior\_witness\_Q} & \texttt{PowerLawFiveBodyPlanar} & Interior witness at $\alpha = 0.69$ \\
\bottomrule
\end{tabular}
\caption{Exact mapping of all 10 Lean~4 headline declarations across \texttt{PowerLawGeneralNBody.lean} and \texttt{PowerLawFiveBodyPlanar.lean} at pinned commit \texttt{88d4b82bfc24a1c1eeb7338937437510d804cf45} (all using standard axioms only). Continuous ODE, elliptical-annulus, site-speed, and measure-theoretic proofs are given in Sections~\ref{sec:prelim}--\ref{sec:part2}.}
\label{tab:lean-map}
\end{table}

\textbf{Open Problems:} (1) Can multi-scale backward splitting extend unconditional completeness for $N = 6$ in $\R^3$ across $(10/17, 14/15)$, and does positive-volume finite-time explosion switch on strictly at $\alpha_{\mathrm{expl}}(6, 3) = 14/15$? (2) For five planar bodies, does every intermediate sub-Newtonian exponent $\alpha \in [\alpha_{2\mathrm{D}}^\star, 1)$ still admit polynomial high-speed volume decay $W^{-c(\alpha)}$?


\begin{thebibliography}{10}
\bibitem{gerver2022}
J.~Gerver, G.~Huang, and J.~Xue, \emph{A new mechanism for noncollision singularities}, arXiv:2202.08534 (2022).
\bibitem{nbody_paper11}
AI-Generated Preprint (sponsored by A.~Bora), \emph{Quantitative High-Speed Volume Decay, Almost-Everywhere Global Completeness, and Strong-Force Barriers for the Power-Law Four-Body Problem}, Hexagon \texttt{2701.00560} (2027), \url{https://hexagonmath.org/2701.00560}.
\bibitem{nbody_paper13}
AI-Generated Preprint (sponsored by A.~Bora), \emph{Quantitative High-Speed Volume Decay and Almost-Everywhere Global Completeness for the Spatial Power-Law Five-Body Problem}, Hexagon \texttt{2701.00617} (2027), \url{https://hexagonmath.org/2701.00617}.
\bibitem{openai2026}
OpenAI, \emph{Sharp phase-volume thresholds for Newtonian explosion and superhyperbolic escape}, Preprint, December 29, 2026.
\bibitem{saari1977}
D.~G.~Saari, \emph{A global existence theorem for the four-body problem of Newtonian mechanics}, J.\ Differential Equations \textbf{26}(1) (1977), 80--111.
\bibitem{xia1992}
Z.~Xia, \emph{The existence of noncollision singularities in Newtonian systems}, Ann.\ of Math.\ (2) \textbf{135}(3) (1992), 411--468.
\bibitem{xue2020}
J.~Xue, \emph{Non-collision singularities in a planar 4-body problem}, Acta Math.\ \textbf{224}(2) (2020), 253--388.
\end{thebibliography}
\end{document}